\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=21.55cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,needspace}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}

\newcommand{\C}{\mathbb C}

\usepackage{esint,bm,mathrsfs}

\newcommand{\E}{\mathbb E}

\title[Sharp Rescaling Constants]{Sharp Rescaling Constants for Rank-One Operators}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\hypersetup{pdftitle={Sharp Rescaling Constants for Rank-One Operators},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}

\begin{document}
\begin{abstract}
We determine the best constant in Tselishchev's rescaling problem. For unconditionally convergent rank-one expansions the optimal universal ratio of the common upper Bessel bound to the unconditional norm is $4/\pi$ over $\C$ and $\pi/2$ over $\R$. We obtain the exact constant for each pair of finite dimensions and the same complex constant for complete boundedness.
\end{abstract}
\maketitle
\section{Introduction}

Stoeva and Balazs \cite[Conjecture 1]{SB} asked whether the scalar coefficients of an unconditionally convergent multiplier can be distributed between two Bessel sequences. Balazs, Freeman, Popescu and Speckbacher \cite[Conjecture 1.2 and Theorem 2.1]{BF} formulated a quantitative version and related it to finite families. Balazs, Corso and Stoeva \cite[Section 4]{BCS} studied the relation with weighted frames.

Tselishchev \cite[Theorems 2.2 and 2.3]{T} proved the rescaling and complete boundedness results. In \cite[Section 2.6, Remark 1]{T} he noted the improvement available from Gaussians and left the best constant open. We address this last question. The sharp lower bound requires examples for which the cost of balancing both families can be certified independently of the choice of weights.

Let $H_1,H_2$ be Hilbert spaces over $\mathbb F=\R$ or $\C$, with inner products linear in the first argument. Write $T_nx=m_n\langle x,\psi_n\rangle\phi_n$ and put
\[
 C=\sup_{\|x\|=\|y\|=1}\sum_n |m_n|\,|\langle x,\psi_n\rangle|\,|\langle y,\phi_n\rangle|.
\]
This equals the supremum of $\|\sum_{n\in J}\epsilon_n T_n\|$ over finite $J$ and unimodular scalars, by aligning the scalar summands for each $x,y$. Put $b(f)=\sup_{\|x\|=1}\sum_n|\langle x,f_n\rangle|^2$ and
\[
 B=\inf_{\substack{\alpha_n\,\overline{\beta_n}=m_n\\\text{for all }n}}
 \max\{b((\alpha_n\phi_n)),b((\beta_n\psi_n))\}.
\]
In words, the product of $\alpha_n$ and the complex conjugate of $\beta_n$ must equal $m_n$. Indeed, linearity in the first variable gives $\langle x,\beta_n\psi_n\rangle=\overline{\beta_n}\langle x,\psi_n\rangle$. For $a_n=\alpha_n\phi_n$ and $b_n=\beta_n\psi_n$ we have
\begin{equation}\label{factor}
 \langle x,b_n\rangle a_n
 =\alpha_n\,\overline{\beta_n}\langle x,\psi_n\rangle\phi_n=T_nx .
\end{equation}
Thus $B$ measures squared analysis norms. For fixed unit vectors $x,y$ the Cauchy--Schwarz inequality gives
\begin{align*}
 \sum_n|\langle T_nx,y\rangle|
 &=\sum_n|\langle x,b_n\rangle|\,|\langle a_n,y\rangle|\\
 &\le\left(\sum_n|\langle x,b_n\rangle|^2\right)^{1/2}
      \left(\sum_n|\langle a_n,y\rangle|^2\right)^{1/2}
 \le\sqrt{b((a_n))b((b_n))}.
\end{align*}
The geometric mean is bounded by the larger cost. Taking the supremum in $x,y$ and then the infimum over admissible factors gives $C\le B$.

\begin{theorem}\label{main}
Let $\mu_d$ be the mean modulus of the first coordinate of a uniform unit vector in $\mathbb F^d$. If $\dim H_1=p$ and $\dim H_2=q$ are positive and finite, the least constant in $B\le K_{p,q}C$ is
\[
 K_{p,q}=\frac1{\sqrt{pq}\,\mu_p\mu_q}.
\]
For arbitrary Hilbert spaces and countable families with $C<\infty$ the least universal constant is $K_{\C}=4/\pi$ or $K_{\R}=\pi/2$, respectively. Finite families suffice to test all these constants.
\end{theorem}
We first work with finitely many nonzero operators. All finite families can be compressed to the spans of their two sets of vectors without changing either norm.

\section{The cost of balancing two families}
For a unit vector $y$ let $u(y)_n=|\langle y,\phi_n\rangle|^2$ and define $v(x)$ using $\psi_n$. Denote the convex hulls of these two ranges by $U,V$. They are compact in finite dimensions. By spectral decomposition,
\[
 U=\{(\langle D\phi_n,\phi_n\rangle)_n:D\ge0,\ \operatorname{tr}D=1\},
\]
and similarly for $V$. Indeed, a positive matrix of trace one is a convex combination of orthogonal projections of rank one.
\begin{lemma}\label{dual}
For $r_n=|m_n|$ one has
\[
 B=\max_{u\in U,v\in V}\sum_n r_n\sqrt{u_nv_n}.
\]
\end{lemma}
\begin{proof}
For each active index $T_n\ne0$, the numbers $r_n,\|\psi_n\|,\|\phi_n\|$ are positive. The constraint gives $|\beta_n|^2=r_n^2/t_n$ with $t_n=|\alpha_n|^2>0$. Conversely any $t_n>0$ is possible by taking $\alpha_n=\sqrt{t_n}$ and $\beta_n=\overline{m_n}/\sqrt{t_n}$. Since a linear functional has the same supremum on a set and on its convex hull, the two costs are
\[
 P(t)=\max_{u\in U}\sum_n t_nu_n,\qquad
 Q(t)=\max_{v\in V}\sum_n r_n^2v_n/t_n .
\]
For any $s>0$ the costs of $st$ are $sP(t)$ and $Q(t)/s$. Their product is fixed and positive. Both their maximum and their arithmetic mean dominate $\sqrt{P(t)Q(t)}$ and attain it at $s=\sqrt{Q(t)/P(t)}$. Thus
\[
 \inf_{s>0}\max\{P(st),Q(st)\}
 =\inf_{s>0}\frac{P(st)+Q(st)}2=\sqrt{P(t)Q(t)}.
\]
As $s,t$ vary, $st$ covers the whole positive orthant. Taking the infimum over $t$ shows that $B$ equals the infimum of the arithmetic mean. The latter is
\[
 \inf_{t>0}\max_{U\times V}\frac12\sum_n(t_nu_n+r_n^2v_n/t_n).
\]
The expression is continuous and affine on the compact convex pair of hulls and continuous convex on the positive orthant. Sion's theorem \cite{S} interchanges the extrema. After interchanging the extrema the variables $t_n$ are independent. For each index we have
\[
 \frac12(t_nu_n+r_n^2v_n/t_n)-r_n\sqrt{u_nv_n}
 =\frac12\left(\sqrt{t_nu_n}-r_n\sqrt{v_n/t_n}\right)^2 .
\]
For positive $u_n,v_n$ equality holds at $t_n=r_n\sqrt{v_n/u_n}$. For $u_n=0<v_n$ send $t_n$ to infinity, and for $v_n=0<u_n$ send it to zero. If both vanish the term is zero identically. There are only finitely many indices, so the infimum of the sum is the sum of these infima. The resulting function is continuous on $U\times V$ and attains its maximum there.

To see attainment in the original problem, recall that every $T_n$ is nonzero. Testing $P(t)\le M$ on $\phi_n/\|\phi_n\|$ gives $t_n\|\phi_n\|^2\le M$. Testing $Q(t)\le M$ on $\psi_n/\|\psi_n\|$ gives $r_n^2\|\psi_n\|^2/t_n\le M$. Combining these yields
\begin{equation}\label{box}
 r_n^2\|\psi_n\|^2/M\le t_n\le M/\|\phi_n\|^2
\end{equation}
for every index. Taking $M$ larger than the cost at $t=(1,\ldots,1)$ puts the tail of any minimizing sequence in a finite product of compact intervals bounded away from zero. Continuity of the two costs on this product proves attainment.
\end{proof}

\section{Gaussian upper bounds}
Let $G_d$ have independent standard real or circular complex Gaussian coordinates of second moment one. Set $c=\E|G_1|$, equal to $\sqrt{2/\pi}$ or $\sqrt{\pi}/2$ by integrating the real normal or complex radial density. Independence of radius and direction gives
\[
 \mu_d=c/\E\|G_d\|,\qquad
 \E\|G_d\|=
 \begin{cases}
 \sqrt2\,\Gamma((d+1)/2)/\Gamma(d/2)&(\R),\\
 \Gamma(d+1/2)/\Gamma(d)&(\C).
 \end{cases}
\]
For the radial computation the real density is proportional to $r^{d-1}e^{-r^2/2}$ and the complex density to $r^{2d-1}e^{-r^2}$. In both cases normalization cancels in the ratio
\[
 \frac{\int_0^\infty r^m e^{-a r^2}\,dr}{\int_0^\infty r^{m-1}e^{-a r^2}\,dr}
 =a^{-1/2}\frac{\Gamma((m+1)/2)}{\Gamma(m/2)}
\]
by setting $u=ar^2$. The choices $(m,a)=(d,1/2)$ and $(2d,1)$ give the stated values. Writing $G_d=R\Theta$ with independent radius $R$ and uniform direction $\Theta$ gives $c=\E[R|\Theta_1|]=\E R\,\mu_d$.

For a density matrix $D$ with eigenvalues $\lambda_j$,
\[
 \E\|D^{1/2}G_d\|=\E\sqrt{\sum_j\lambda_j|G_j'|^2}
 \le \frac{\E\|G_d\|}{\sqrt d},
\]
where $G_j'$ are its scalar coordinates in an eigenbasis. The function of the eigenvalues is symmetric and concave. Indeed for each realization the square root is applied to a nonnegative linear function of the eigenvalues, and the joint law of the coordinates is invariant under permutations. Denoting the expectation by $F$, each entry of the average of the $d!$ permuted eigenvalue vectors is $\sum_j\lambda_j/d=1/d$. Hence
\[
 F(\lambda)=\frac1{d!}\sum_\pi F(\pi\lambda)
 \le F\left(\frac1{d!}\sum_\pi\pi\lambda\right)
 =F(1/d,\ldots,1/d)=\frac{\E\|G_d\|}{\sqrt d}.
\]

Choose density matrices realizing the maximizing $u,v$ and independent Gaussian vectors $Y,X$ with these covariances. The scalar projection of $Y$ on $\phi_n$ has the law of $\sqrt{u_n}G_1$, including when $u_n=0$. Independence and homogeneity now give
\[
 c^2 B=\E\sum_n r_n|\langle X,\psi_n\rangle|\,|\langle Y,\phi_n\rangle|
 \le C\E\|X\|\E\|Y\|
 \le \frac{Cc^2}{\sqrt{pq}\,\mu_p\mu_q}.
\]
Also $\E\|X\|,\E\|Y\|\le1$ by their second moments, giving the uniform bound.

\section{Sharpness and matrix coefficients}
Partition the unit spheres of $\mathbb F^q$ and $\mathbb F^p$ into finitely many measurable cells of diameter at most $\delta$, by refining finite covers by balls of radius $\delta/2$. Discard null cells. Take representatives $\phi_i,\psi_j$ and probability masses $a_i,b_j$. Use all pairs with $m_{ij}=a_i b_j$. Write $\nu_q$ for uniform probability on the first sphere and $E_i$ for its cells. For every unit $y$,
\begin{align*}
 \left|\sum_i a_i|\langle y,\phi_i\rangle|-\mu_q\right|
 &\le\sum_i\int_{E_i}\big||\langle y,\phi_i\rangle|-|\langle y,z\rangle|\big|\,d\nu_q(z)\\
 &\le\sum_i\int_{E_i}\|\phi_i-z\|\,d\nu_q(z)\le\delta .
\end{align*}
The integral of the modulus is $\mu_q$ by rotation or unitary invariance. The same calculation on the second sphere bounds the corresponding sum by $\mu_p+\delta$. Multiplying the two estimates gives
\[
 \sum_{ij}m_{ij}|\langle x,\psi_j\rangle||\langle y,\phi_i\rangle|
 \le(\mu_p+\delta)(\mu_q+\delta).
\]
For the reverse estimate in Lemma~\ref{dual}, take the normalized identity matrices $D_1=I_p/p$ and $D_2=I_q/q$. All representatives are unit vectors, so $v_{ij}=\langle D_1\psi_j,\psi_j\rangle=1/p$ and $u_{ij}=\langle D_2\phi_i,\phi_i\rangle=1/q$. Thus
\[
 B\ge\sum_{i,j}\frac{a_i b_j}{\sqrt{pq}}=\frac1{\sqrt{pq}},
 \qquad
 \frac BC\ge\frac1{\sqrt{pq}(\mu_p+\delta)(\mu_q+\delta)}.
\]
Sending $\delta$ to zero gives precisely the upper constant. Taking $p=q\to\infty$ and using the gamma quotient asymptotics gives $\sqrt p\,\mu_p\to c$, proving universal sharpness even for square operators.

\begin{proposition}\label{finitecb}
Over $\C$, for a finite family the map $(z_n)\mapsto\sum z_nT_n$ from $\ell^\infty$ to operators from $H_1$ to $H_2$ has completely bounded norm $B$.
\end{proposition}
\begin{proof}
At matrix size $l$ take contractions $A_n$ on $\C^l$. Write unit test vectors as $X=\sum x_j\otimes e_j$, $Y=\sum y_j\otimes e_j$. Pairing $\sum T_n\otimes A_n$ against them gives
\[
 \sum_n m_n\langle A_n(\langle x_j,\psi_n\rangle)_j,
                        (\langle y_j,\phi_n\rangle)_j\rangle .
\]
The squared lengths of the two displayed coordinate vectors give $v_n,u_n$, since the sums of the rank-one matrices $x_jx_j^*$ and $y_jy_j^*$ have trace one. Call these two vectors $\xi_n,\eta_n$, respectively. Contractivity bounds the modulus of the $n$th summand by $r_n\|\xi_n\|\|\eta_n\|$. For nonzero vectors and $m_n\ne0$, choose the rank-one contraction
\[
 A_n z=\frac{\overline{m_n}}{|m_n|}
 \left\langle z,\frac{\xi_n}{\|\xi_n\|}\right\rangle
 \frac{\eta_n}{\|\eta_n\|}.
\]
Then $m_n\langle A_n\xi_n,\eta_n\rangle=r_n\sqrt{v_nu_n}$. If either vector or $m_n$ vanishes choose $A_n=0$. These choices are independent in $n$, so all summands can attain their positive upper bounds simultaneously. Every pair of density matrices is realized when $l\ge\max(p,q)$ by taking eigenvectors multiplied by square roots of eigenvalues and padding with zeros.
\end{proof}

The equality of Proposition~\ref{finitecb} extends to countable unconditionally convergent families. We prove this in Section~\ref{series} by comparing the finite costs with their common infinite-family infimum.

\section{Passage to series}\label{series}
Suppose $\sum T_nx$ converges unconditionally for every $x$. Let $\mathcal S$ be the collection of finite sums $S=\sum_{n\in J}\epsilon_nT_n$ with unimodular coefficients. Pairing the unconditionally convergent series with $y$ gives an unconditionally convergent scalar series, hence an absolutely convergent one. Therefore
\[
 \sup_{S\in\mathcal S}|\langle y,Sx\rangle|
 \le\sum_n|\langle T_n x,y\rangle|<\infty .
\]
For fixed $x$ apply uniform boundedness to the linear functionals $y\mapsto\langle y,Sx\rangle$ on $H_2$. This yields $\sup_{S\in\mathcal S}\|Sx\|<\infty$ for each $x\in H_1$. A second application on $H_1$ gives $C=\sup_{S\in\mathcal S}\|S\|<\infty$.

Retain only active indices with $T_n\ne0$. If any exist, put $M=K_{\mathbb F}C$ or $K_{p,q}C$ in fixed dimensions. Each finite initial family admits weights in \eqref{box} with both bounds at most $M$. Enumerate the active indices in their original order. If infinitely many are active, write $t^{(N)}$ for the weights on the first $N$ active indices. For each fixed index the interval in \eqref{box} depends only on that index and $M$. Extract a subsequence convergent in the first coordinate, then a subsequence of it convergent in the second, and continue. The diagonal subsequence converges in every fixed coordinate to a positive limit $t_n$.

Fix a finite set $J$ of active indices. All sufficiently late members of the subsequence contain $J$. Passing to the limit in the two finite inequalities gives
\[
 \sum_{n\in J}t_n|\langle y,\phi_n\rangle|^2\le M\|y\|^2,\qquad
 \sum_{n\in J}\frac{r_n^2}{t_n}|\langle x,\psi_n\rangle|^2\le M\|x\|^2 .
\]
No reciprocal is singular because of the lower endpoint in \eqref{box}. Taking increasing finite sets exhausting the active indices proves both full bounds by monotonicity. If there are only finitely many active indices, the finite minimizer already gives these inequalities. Take $\alpha_n=\sqrt{t_n}$ and $\beta_n=\overline{m_n}/\sqrt{t_n}$. Then $\alpha_n\,\overline{\beta_n}=m_n$ and $|\beta_n|^2=r_n^2/t_n$, as required in \eqref{factor} and \eqref{box}.

For zero symbols set both factors to zero. When $m_n\ne0$ but a vector vanishes, scale the other to have squared norm at most $\eta 2^{-n}$ and determine the remaining factor by the product constraint. This costs at most $\eta$ on either side, also when all operators vanish. Letting $\eta\downarrow0$ proves Theorem~\ref{main} with the stated infimum convention. 
For the complex map $\Phi(z)x=\sum_n z_nT_nx$ on $\ell^\infty$, let $C_bx=(\langle x,b_n\rangle)_n$ and $D_a u=\sum_n u_na_n$. For any admissible pair of Bessel families with common bound $L$, \eqref{factor} gives $\Phi(z)=D_a\operatorname{diag}(z_n)C_b$. The series converges in norm because $C_bx\in\ell^2$ and $D_a$ is bounded. At matrix size $l$, the corresponding factorization for a sequence of contractions $A_n$ is
\[
 (D_a\otimes I_l)\operatorname{diag}(A_n)(C_b\otimes I_l).
\]
The outer factors have norms at most $\sqrt L$ and the middle factor has norm at most one. Taking the infimum over $L$ gives $\|\Phi\|_{\rm cb}\le B$.

Conversely, write $B_N$ for the cost of the first $N$ terms. Extending a finite sequence of matrices by zeros gives $\|\Phi\|_{\rm cb}\ge B_N$ by Proposition~\ref{finitecb}, after compression to the two finite spans. Zero operators contribute no cost to the infimum by the preceding argument. If any active term exists, $M_*=\sup_N B_N$ is positive and finite. Apply the diagonal selection above with $M=M_*$ on the active indices, and allow an arbitrarily small extra cost on the zero terms. This gives
\[
 B\le\sup_N B_N\le\|\Phi\|_{\rm cb}\le B .
\]
If every term vanishes, all three quantities are zero.

When the sum $S$ is invertible, write $S=D_a C_b$ for synthesis and analysis of the rescaled families with common bound $M+\eta$. Then
\[
 \|S^{-1}\|^{-1}\|x\|\le\|Sx\|\le\sqrt{M+\eta}\,\|C_bx\|.
\]
Applying the same argument to $S^*$ gives the other lower frame bound. This recovers the frame implication considered in \cite{BCS,T} with explicit constants.

\Needspace{5\baselineskip}
\section*{Lean formalization}
Lean 4 source files associated with this paper are available in the
\href{https://github.com/alizeisnotalice/PTZ-Lean/tree/main/Papers/sharp-rescaling-constants-for-rank-one-operators}{PTZ Lean repository}. The files include auxiliary results and results stated under explicit hypotheses. Their coverage of the theorems in this paper has not been independently verified, and a complete formal verification of the paper is not claimed.

\section*{Declaration of AI use}
OpenAI Codex assisted with mathematical reasoning, literature searches, drafting and typesetting. The authors are responsible for the statements, proofs and references in this manuscript.

\end{document}